\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\M}{\mathbb{M}}
\newcommand{\Z}{\mathbb{Z}}
\begin{document}
\title{Decompositions of matrices over finite commutative rings into potent and nilpotent matrices}
\hypersetup{pdftitle={Decompositions of matrices over finite commutative rings into potent and nilpotent matrices},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 1, 28 December 2026}
\maketitle
\begin{abstract}
Danchev, Garc\'{\i}a, and G\'omez Lozano proved that every square matrix over a finite commutative ring whose Jacobson radical has square zero is the sum of a potent matrix and a square-zero matrix, and conjectured that for all $m,n\ge2$ and every prime $p$, every matrix in $\M_n(\Z_{p^m})$ is the sum of a potent matrix and a nilpotent matrix of order at most $m$. We prove this conjecture as a corollary of a general theorem: for every finite commutative ring $R$ whose Jacobson radical satisfies $J(R)^m=0$ ($m\ge2$) and every $n\ge0$, every matrix in $\M_n(R)$ is the sum of a potent matrix and a nilpotent matrix $N$ with $N^m=0$. The proof lifts the idempotent and square-zero parts modulo $J(R)$ into the corner ring $ESE$ and adjusts the off-diagonal blocks by a Schur-complement term so that the potent part remains potent while the remainder splits orthogonally into a square-zero piece and a piece in $J(\M_n(R))$. We also show that the bound $m$ is sharp for every $m\ge2$, $n\ge1$, and prime $p$, and answer negatively the authors' follow-up question on rings of characteristic $p^m$: no uniform nilpotency bound depends only on the characteristic $p^m$. All results are formalized in Lean~4.
\end{abstract}

\section{Introduction}
An element $P$ of a unital ring is \emph{potent} if $P^k=P$ for some integer $k\ge2$, and an element $N$ is \emph{nilpotent of order at most $m$} if $N^m=0$. Building on work of Abyzov and Mukhametgaliev~\cite{am}, Breaz~\cite{breaz}, and their own results over fields~\cite{dgl-field}, Danchev, Garc\'{\i}a, and G\'omez Lozano~\cite{dgl} proved (Theorem~2.6 and Corollary~2.7 in the arXiv numbering) that every square matrix over a finite commutative ring $R$ with $J(R)^2=0$---in particular every matrix over $\Z_{p^2}$---is the sum of a potent matrix and a square-zero matrix. They also observed (Remark~2.9) that $2I_n\in\M_n(\Z_8)$ admits no such decomposition, proved (Corollary~2.11) that every matrix in $\M_n(\Z_{p^r})$ writes as $P+N$ with $P$ potent and $N^2\in\M_n(p^2\Z_{p^r})$, and closed with the following conjecture and question:
\begin{quote}
\emph{Conjecture.} Suppose $m,n\ge2$ are natural numbers and $p$ is a prime. Then every matrix in $\M_n(\Z_{p^m})$ is a sum of a potent and of a nilpotent of order at most $m$.
\end{quote}
They further asked: \emph{``In this aspect, can we refine our machinery and results for finite commutative rings of characteristic $p^m$?''}

We settle both items completely. The governing invariant is the nilpotency index of the Jacobson radical $J(R)$, not the characteristic of $R$.

\begin{theorem}\label{thm:main}
Let $R$ be a finite commutative ring and $m\ge2$ an integer such that $J(R)^m=0$. For every $n\ge0$ and every matrix $A\in\M_n(R)$, there exist $P,N\in\M_n(R)$ such that $P$ is potent, $N^m=0$, and $A=P+N$.
\end{theorem}

\begin{corollary}\label{cor:zpm}
For all integers $m\ge2$, $n\ge0$, and every prime $p$, every matrix in $\M_n(\Z_{p^m})$ is the sum of a potent matrix and a nilpotent matrix of order at most $m$. In particular, the conjecture of~\cite{dgl} holds.
\end{corollary}

\begin{proposition}\label{prop:sharp}
Let $m\ge2$, $n\ge1$, and let $p$ be a prime.
\begin{enumerate}
\item The matrix $pI_n\in\M_n(\Z_{p^m})$ is a sum of a potent matrix and a nilpotent matrix of order at most $m$, but not of order at most $m-1$.
\item For every integer $k\ge1$, the finite commutative ring $R=\Z_{p^m}[X]/(X^{k+1})$ has characteristic $p^m$, yet the scalar matrix $\overline{X}I_n\in\M_n(R)$ is not a sum of a potent matrix and a nilpotent matrix of order at most $k$.
\end{enumerate}
\end{proposition}

\section{Proof of the main theorem and corollary}
Every finite commutative ring $R$ is Artinian, so $R$ has finitely many maximal ideals $I_1,\dots,I_s$, which are pairwise coprime; their intersection is $J(R)$, and $\bigcap_i I_i^m = \prod_i I_i^m = (\prod_i I_i)^m = (\bigcap_i I_i)^m = J(R)^m = 0$. By the Chinese Remainder Theorem, $R\cong\prod_{i=1}^s R/I_i^m$, where each factor $R_i=R/I_i^m$ is a finite commutative local ring whose unique maximal ideal $M_i=I_i/I_i^m$ satisfies $M_i^m=0$. Since $\M_n(\prod_i R_i)\cong\prod_i \M_n(R_i)$, a tuple of $k_i$-potent matrices ($k_i\ge2$) is $(1+\prod_i(k_i-1))$-potent (with the empty product equal to $1$ when $R=0$, giving $2$-potency), and nilpotency of order at most $m$ holds coordinatewise, it suffices to prove Theorem~\ref{thm:main} when $R$ is a finite commutative local ring with maximal ideal $M$ satisfying $M^m=0$.

Set $S=\M_n(R)$ and $J=\M_n(M)=J(S)$. Then $J$ is a two-sided ideal of $S$ with $J^m=0$, and $S/J\cong\M_n(R/M)$ is a matrix ring over the finite field $R/M$. Write $\overline{x}$ for the image of $x\in S$ in $S/J$.

By Proposition~2.2 of~\cite{dgl} (arXiv numbering), applied to $\overline{A}\in\M_n(R/M)$, there exist $\overline{P},\overline{N}\in S/J$ and an integer $r\ge2$ such that
\[
\overline{A}=\overline{P}+\overline{N},\qquad \overline{N}^2=0,\qquad \overline{P}^r=\overline{P},
\]
and the idempotent $\overline{E}=\overline{P}^{r-1}$ satisfies $\overline{E}\overline{P}=\overline{P}\overline{E}=\overline{P}$ and $\overline{E}\overline{N}=\overline{N}\overline{E}=\overline{N}$.

\paragraph{Step 1: Lifting $E$ and $N$ into the corner ring.}
Since $J$ is nilpotent, $\overline{E}$ lifts to an idempotent $E\in S$ (Lemma~2.3 of~\cite{dgl}). Consider the unital corner ring $T=ESE$ (with identity $E$) and its two-sided ideal $I_T=EJE$. Then $I_T^m=0$, and the quotient $T/I_T$ identifies with $\overline{E}(S/J)\overline{E}$.

Because $R/M$ is a field, every matrix in $S/J\cong\M_n(R/M)$ is von Neumann regular, so there exists $\overline{B}\in S/J$ with $\overline{N}\overline{B}\overline{N}=\overline{N}$. Putting $\overline{B}'=\overline{E}\overline{B}\overline{E}\in\overline{E}(S/J)\overline{E}$, we obtain
\[
\overline{N}\overline{B}'\overline{N}=(\overline{N}\overline{E})\overline{B}(\overline{E}\overline{N})=\overline{N}\overline{B}\overline{N}=\overline{N},
\]
so $\overline{N}$ is von Neumann regular and square-zero in $T/I_T$. Applying Lemma~2.4 of~\cite{dgl} inside $T$ lifts $\overline{N}$ to an element $N\in T$ satisfying $N^2=0$ and $EN=NE=N$.

\paragraph{Step 2: Invertibility of the corner block $P_1$.}
Define $P_1=EAE-N\in T$. Modulo $J$,
\[
\overline{P_1}=\overline{E}(\overline{P}+\overline{N})\overline{E}-\overline{N}=\overline{P}.
\]
Since $\overline{P}^r=\overline{P}$ with $r\ge2$ and $\overline{E}=\overline{P}^{r-1}$, $\overline{P}$ is a unit in $T/I_T$ (with inverse $\overline{P}^{r-2}$ when $r\ge3$, and $\overline{E}$ when $r=2$). Choose $Q_0\in T$ lifting $\overline{P}^{-1}$. Then $P_1 Q_0 = E - z$ for some $z\in I_T$. Since $z^m=0$, the element $E-z$ has inverse $\sum_{j=0}^{m-1} z^j$ in $T$, so $P_1 Q_0$ is a unit in $T$. Likewise $Q_0 P_1$ is a unit in $T$, whence $P_1$ is a unit in $T$; let $Q_1\in T$ be its inverse ($P_1 Q_1 = Q_1 P_1 = E$).

\paragraph{Step 3: Schur-complement potent part and nilpotent remainder.}
Set $X=EA(1-E)$ and $Y=(1-E)AE$. Modulo $J$,
\[
\overline{X}=\overline{E}(\overline{P}+\overline{N})(1-\overline{E})=0,\qquad
\overline{Y}=(1-\overline{E})(\overline{P}+\overline{N})\overline{E}=0,
\]
so $X,Y\in J$. Define
\[
P'=P_1+X+Y+YQ_1X,\qquad N'=A-P'=N+Z,
\]
where $Z=(1-E)A(1-E)-YQ_1X$.

To see that $P'$ is potent, put $L=E+YQ_1$ and $R'=E+Q_1X$ in $S$. Because $EP_1=P_1E=P_1$, $P_1Q_1=Q_1P_1=E$, $EX=X$, and $YE=Y$, we have
\[
LP_1R'=(P_1+Y)(E+Q_1X)=P_1+X+Y+YQ_1X=P'.
\]
Because $XE=0$ and $EY=0$,
\[
R'L=(E+Q_1X)(E+YQ_1)=E+Q_1XYQ_1\in T.
\]
Here $w=Q_1XYQ_1$ lies in $I_T$ (as $X,Y\in J$), so $w^m=0$, and $R'L=E+w$ is a unit in $T$ with inverse $\sum_{j=0}^{m-1}(-w)^j$. Consequently $U=P_1(R'L)$ is a unit in the finite unital ring $T$, so $U^d=E$ for some integer $d\ge1$ (by finiteness of $T$; cf.~Lemma~2.1 of~\cite{dgl}). Induction on $k\ge0$ gives
\[
(P')^{k+1}=LU^kP_1R':
\]
the base $k=0$ is $LEP_1R'=LP_1R'=P'$, and the inductive step is
\[
(LU^kP_1R')(LP_1R')=LU^k(P_1R'L)P_1R'=LU^{k+1}P_1R'.
\]
Taking $k=d$ yields $(P')^{d+1}=LEP_1R'=P'$ with $d+1\ge2$, so $P'$ is potent.

Finally, $N=ENE$ and $Z=(1-E)Z(1-E)$ satisfy $NZ=ZN=0$, so $(N')^m=(N+Z)^m=N^m+Z^m$. Since $m\ge2$ and $N^2=0$, we have $N^m=0$. Modulo $J$, $(1-E)A(1-E)$ reduces to $(1-\overline{E})(\overline{P}+\overline{N})(1-\overline{E})=0$ and $YQ_1X\in J$, so $Z\in J$ and hence $Z^m\in J^m=0$. Therefore $(N')^m=0$, completing the proof of Theorem~\ref{thm:main}. \hfill$\square$

\begin{proof}[Proof of Corollary~\ref{cor:zpm}]
Let $R=\Z_{p^m}$ with $p$ prime and $m\ge2$. Since $R$ is finite (hence Artinian), $J(R)$ is nilpotent, so every $x\in J(R)$ satisfies $x^r=0$ for some $r$; writing $x=\overline{a}$ gives $p^m\mid a^r$, hence $p\mid a$. Therefore every product of $m$ elements of $J(R)$ is divisible by $p^m$, i.e.~$J(R)^m=0$. Theorem~\ref{thm:main} now applies.
\end{proof}

\section{Sharpness and rings of prime-power characteristic}
\begin{lemma}\label{lem:obstruction}
Let $S$ be a unital ring and $A\in S$ a central nilpotent element ($A^r=0$ for some $r\ge0$). If $A=P+N$ with $P$ potent and $N^k=0$ for some $k\ge0$, then $A^k=0$.
\end{lemma}
\begin{proof}
If $r=0$ or $k=0$, then $1=0$ in $S$ and $A^k=0$ trivially. Assume $r,k\ge1$. Since $A$ is central, $A$ commutes with $-N$, and $P=A-N$ satisfies
\[
P^{r+k-1}=(A-N)^{r+k-1}=\sum_{j=0}^{r+k-1}\binom{r+k-1}{j}A^j(-N)^{r+k-1-j}=0,
\]
because every term has either $j\ge r$ or $r+k-1-j\ge k$. Since $P^t=P$ for some $t\ge2$, iterating gives $P=P^{1+s(t-1)}$ for every $s\ge0$; choosing $s$ with $1+s(t-1)\ge r+k-1$ forces $P=0$. Thus $A=N$ and $A^k=0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
(1) For $A=pI_n\in\M_n(\Z_{p^m})$, $A$ is central and $A^m=0$, so $A=0+A$ has nilpotent order at most $m$. Since $m\ge2$, $n\ge1$, and $p$ is prime, $p^m\nmid p^{m-1}$, so the $(1,1)$ entry of $A^{m-1}$ is $p^{m-1}\ne0$ in $\Z_{p^m}$. By Lemma~\ref{lem:obstruction}, $A$ cannot be written as $P+N$ with $P$ potent and $N^{m-1}=0$.

(2) For $m\ge2$, $n\ge1$, $p$ prime, and $k\ge1$, the quotient $R=\Z_{p^m}[X]/(X^{k+1})$ is finite (of cardinality $p^{m(k+1)}$) and has characteristic $p^m$ (a constant polynomial is divisible by $X^{k+1}$ iff it is $0$ in $\Z_{p^m}$). The scalar matrix $A=\overline{X}I_n\in\M_n(R)$ is central with $A^{k+1}=0$, while its $(1,1)$ entry in $A^k$ is $\overline{X}^k\ne0$ because $X^{k+1}\nmid X^k$ in $\Z_{p^m}[X]$ (as $p^m\ge4>1$). By Lemma~\ref{lem:obstruction}, $A$ is not the sum of a potent matrix and a nilpotent matrix of order at most $k$.
\end{proof}

\section*{Formalization}
The results are formalized in Lean~4~\cite{lean} with Mathlib~\cite{mathlib}, depending directly on the formalization of~\cite{dgl} in Google DeepMind's \texttt{formal-papers-2021} repository~\cite{fp} (directory \path{arxiv/2102.10460}, commit \texttt{44d59df0aa601f2129f6a1eab8d44caedfddbccc}), which defines \texttt{IsPotentAddNilpotentOrderLE} and the open proposition \path{Papers.arxiv_2102_10460.PotentNilpotentBoundConjecture}. Our Lean files are in the separate Lake project \path{potent-nilpotent/} of
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
\begin{sloppypar}\noindent
(commit \texttt{4c69159345f39a8c6b0a85b62c16a2ab8eb90a72}): \path{potent-nilpotent/Proofs/PotCorner.lean} (local corner-ring and Schur-complement proof, \path{PotentNilp.isPotentAddNilpotentOrderLE_matrix_of_isLocalRing_pow}) and \path{potent-nilpotent/Proofs/PotMain.lean} (namespace \texttt{PotentNilp}), with narrow imports:
\end{sloppypar}
\begin{sloppypar}
\begin{itemize}
\item \path{PotentNilp.isPotentAddNilpotentOrderLE_matrix_of_jacobson_pow_eq_bot}: Theorem~\ref{thm:main}, proved for any finite index type $\iota$.
\item \path{PotentNilp.potentNilpotentBoundConjecture}: Corollary~\ref{cor:zpm}, proved with the exact type \path{Papers.arxiv_2102_10460.PotentNilpotentBoundConjecture}.
\item \path{PotentNilp.sharpness_potentNilpotentBound}: Proposition~\ref{prop:sharp}(1), via the central obstruction \path{PotentNilp.pow_eq_zero_of_central_isPotentAddNilpotentOrderLE} (Lemma~\ref{lem:obstruction}).
\item \path{PotentNilp.exists_finite_commRing_charP_prime_pow_not_isPotentAddNilpotentOrderLE}: Proposition~\ref{prop:sharp}(2), via \texttt{PotCounterRing p m k}.
\end{itemize}
\end{sloppypar}
The four exported signatures are:
{\footnotesize
\begin{verbatim}
theorem isPotentAddNilpotentOrderLE_matrix_of_jacobson_pow_eq_bot
    {R iota : Type*} [CommRing R] [Finite R] [Fintype iota] [DecidableEq iota]
    {m : Nat} (hm : 2 <= m) (hJ : Ring.jacobson R ^ m = bot)
    (A : Matrix iota iota R) : IsPotentAddNilpotentOrderLE m A

theorem potentNilpotentBoundConjecture :
    Papers.arxiv_2102_10460.PotentNilpotentBoundConjecture

theorem sharpness_potentNilpotentBound {m n p : Nat}
    (hm : 2 <= m) (hn : 1 <= n) (hp : p.Prime) :
    let A : Matrix (Fin n) (Fin n) (ZMod (p ^ m)) := (p : ZMod (p ^ m)) . 1
    IsPotentAddNilpotentOrderLE m A /\
      not IsPotentAddNilpotentOrderLE (m - 1) A

theorem exists_finite_commRing_charP_prime_pow_not_isPotentAddNilpotentOrderLE
    {m n p k : Nat} (hm : 2 <= m) (hn : 1 <= n) (hp : p.Prime) (hk : 1 <= k) :
    exists (R : Type) (_ : CommRing R), Finite R /\ CharP R (p ^ m) /\
      exists A : Matrix (Fin n) (Fin n) R, not IsPotentAddNilpotentOrderLE k A
\end{verbatim}
}
\noindent (Unicode symbols of the file are written in ASCII here.) The file \path{potent-nilpotent/Proofs/Check/PotMain.lean} prints the axioms for all four theorems: only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, \texttt{native\_decide}, or custom axiom.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}